\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor,hyperref}
\definecolor{ink}{HTML}{153553}
\definecolor{sea}{HTML}{006458}
\hypersetup{colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
pdftitle={The second largest Sombor index of chemical trees in two residue classes},
pdfauthor={Daniel Cahill}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\cl}[3]{\mathcal C(#1,#2,#3)}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The second largest Sombor index of\\[4pt]
chemical trees in two residue classes}\par\medskip
{\large Daniel Cahill}\par
\end{center}
\begin{abstract}
We determine the second largest distinct Sombor index and all trees attaining
it for chemical trees of orders $3k$ and $3k+1$, $k\ge3$. The values
proposed by Kovijani\'{c} Vuki\'{c}evi\'{c} are sharp except at order ten, where the
proposed second value is the maximum. A symmetric edge identity separates
every tree with two or more vertices of degree two or three from the
leading two levels. The proof includes explicit constructions at every
order and a Lean formalisation.
\end{abstract}

\section{The two highest values}
A chemical tree is a finite simple connected acyclic graph of maximum
degree at most four. With $d_v$ the degree of $v$, put
\[
 \SO(T)=\sum_{uv\in E(T)}\sqrt{d_u^2+d_v^2}.
\]
We rank the distinct attained values at each order. Thus a tree is second
exactly when the set of attained values strictly above its own is a singleton.

The maxima in the two residue classes appear in \cite[Theorems 1 and 2]{kv}.
Our question is the next value, posed in \cite[\S5, Conjectures 1 and 2]{kv}.
Write $a=\sqrt{17}$ and $c=\sqrt{32}=4\sqrt2$. For the given $k$, let
$\cl h j \ell$ denote the class with $k-1$ vertices of degree four,
a unique vertex of degree $h\in\{2,3\}$, and all other vertices of degree
one. The special vertex has $j$ neighbours of degree four and $\ell$
leaf neighbours, so $j+\ell=h$.

\begin{theorem}\label{top}
The largest and second largest distinct values are as follows. In each
row the indicated class consists of all trees attaining that value.
Both rows for each order are attained.
\end{theorem}

\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll ll@{}}
\toprule
Order & Rank & Sombor index & Class\\
\midrule
$3k$, $k\ge3$ & First & $2ka+4\sqrt5+(k-3)c$ & $\cl 2 2 0$\\
 & Second & $(2k-1)a+3\sqrt5+(k-2)c$ & $\cl 2 1 1$\\
\midrule
$3k+1$, $k\ge4$ & First & $(2k+1)a+15+(k-4)c$ & $\cl 3 3 0$\\
 & Second & $2ka+10+\sqrt{10}+(k-3)c$ & $\cl 3 2 1$\\
\midrule
$10$, $k=3$ & First & $6a+10+\sqrt{10}$ & $\cl 3 2 1$\\
 & Second & $5a+5+2\sqrt{10}+c$ & $\cl 3 1 2$\\
\bottomrule
\end{tabular}
\end{center}
At ten, the upper bound in Conjecture 2 is strict for every second tree.
Its equality condition is also false on that domain. Thus the literal
conditional statement survives, while the intended sharp value requires
the last row of the table.

\clearpage
\section{An edge identity and a strict gap}
Write $n_i=|\{v:d_v=i\}|$. For a tree of order $n\ge2$,
\begin{equation}\label{hand}
 \sum_{i=1}^4 n_i=n,\qquad
 n_2+2n_3+3n_4=n-2,\qquad n_1=2+n_3+2n_4
\end{equation}
by the degree sum. Define
\[
 w(i,j)=\sqrt{i^2+j^2},\qquad
 r(i,j)=w(4,i)+w(4,j)-c-w(i,j).
\]
For $i,j\le4$ the loss $r(i,j)$ is nonnegative. Indeed,
\[
 w(4,j)-w(i,j)=\frac{16-i^2}{w(4,j)+w(i,j)}
 \ \ge\ w(4,4)-w(i,4).
\]
In particular $r(4,j)=r(i,4)=0$. This is the symmetric form of the
deficit obtained by comparing each parent with a vertex of degree four.
It avoids any choice of root.

Put $s=(2a+c)/3$, $B_n=(n-2)s+2a-c$ and define
\[
 P_i=a+(i-1)(s-a)-\bigl(iw(4,i)-(i-1)c\bigr),\qquad
 R=\sum_{uv\in E(T)}r(d_u,d_v).
\]
\begin{lemma}\label{identity}
Every chemical tree of order at least two satisfies
\[
 \SO(T)=B_n-P_2n_2-P_3n_3-R .
\]
\end{lemma}
\begin{proof}
Summing $\SO$ and $R$ by incidences gives
$\sum_v d_vw(4,d_v)-(n-1)c$.
Since $\sum_v(d_v-1)=n-2$, this is
\[
 \sum_v\bigl(d_v w(4,d_v)-(d_v-1)c\bigr)-c
 =na+(n-2)(s-a)-c-\sum_v P_{d_v}.
\]
The degree-one and degree-four penalties are $P_1=P_4=0$, giving the identity.
\end{proof}

Set $L_h=r(h,1)$ for $h=2,3$. Writing $b=\sqrt{20}$ gives
\[
 \begin{array}{ll}
 P_2=s-2b+c,& L_2=a+b-c-\sqrt5,\\
 P_3=2s-a-15+2c,& L_3=a+5-c-\sqrt{10}.
 \end{array}
\]
For an exact comparison take
\[
 (t_{17},t_{20},t_{32},t_5,t_{10})=(4123,4472,5656,2236,3162).
\]
In each case, squaring gives
$t_m^2<10^6 m<(t_m+1)^2$. Substitution of these rational endpoints gives
\begin{equation}\label{gap}
 P_2,P_3>\tfrac{13}{10},\qquad L_2,L_3>0,\qquad
 P_2+L_2,\ P_3+2L_3<\tfrac{26}{10}.
\end{equation}
Consequently, whenever $n_2+n_3\ge2$, the score is strictly below
$B_n-26/10$. This exclusion applies even if the maximum degree is less
than four.

\clearpage
\section{Equality, attainment and the boundary order}
\begin{proof}[Proof of Theorem~\ref{top}]
Suppose $n_2+n_3\le1$. By \eqref{hand} the residue $n=3k$ forces
$(n_2,n_3)=(1,0)$ and $n=3k+1$ forces $(0,1)$. In both cases
$n_4=k-1$. Let $v$ be the special vertex and put $h=d_v$.
A connected tree on at least three vertices has no edge between leaves.
Thus the only edges with nonzero loss join $v$ to its $\ell$ leaf
neighbours. Lemma~\ref{identity} yields the exact value
\begin{equation}\label{rank}
 \SO(T)=B_n-P_h-\ell L_h .
\end{equation}
By \eqref{gap} this strictly decreases with $\ell$. Also $h-\ell\le k-1$
because the neighbours are distinct. Hence the least possible $\ell$ is
bounded below by zero, and by one when $h=3$ and $k=3$.

To attain the two smallest allowed counts, start with a star of degree
$h$. Choose $j=h-\ell$ different leaves and attach three fresh leaves
to each. This gives $j$ neighbours of degree four at the centre. If
$j<k-1$, choose a new leaf away from the centre and attach three fresh
leaves to it. Repeat until there are $k-1$ vertices of degree four.
Every step preserves connectedness and acyclicity, and another leaf
away from the centre is always available after the first step. The order is
$1+h+3(k-1)$. This constructs each indicated class since
$1\le j\le\min(h,k-1)$ in all six rows.

In the first two ranges the two smallest counts are $0,1$. At ten they
are $1,2$. By \eqref{gap} the second of the two scores in each range is
strictly above the bound for all excluded trees. Thus there are no other
ties or intervening scores. Substituting in \eqref{rank} gives the table.
\end{proof}

\begin{center}
\setlength{\unitlength}{1mm}
\newcommand{\dotv}[2]{\put(#1,#2){\circle*{1.7}}}
\newcommand{\threev}[2]{\put(#1,#2){\color{sea}\circle*{3.1}}}
\begin{picture}(142,36)
\color{ink}\linethickness{0.42pt}
\put(12,17){\line(1,0){46}}\put(21,8){\line(0,1){18}}\put(49,8){\line(0,1){18}}
\put(35,17){\line(0,1){9}}
\dotv{12}{17}\dotv{21}{17}\dotv{21}{8}\dotv{21}{26}\threev{35}{17}\dotv{35}{26}
\dotv{49}{17}\dotv{49}{8}\dotv{49}{26}\dotv{58}{17}
\put(35,32){\makebox(0,0){\small Maximum}}\put(35,1){\makebox(0,0){\small $4\;-\;3\;-\;4$}}
\put(93,17){\line(1,0){37}}\put(93,8){\line(0,1){18}}
\put(107,8){\line(0,1){18}}\put(121,8){\line(0,1){18}}
\threev{93}{17}\dotv{93}{8}\dotv{93}{26}\dotv{107}{17}\dotv{107}{8}\dotv{107}{26}
\dotv{121}{17}\dotv{121}{8}\dotv{121}{26}\dotv{130}{17}
\put(107,32){\makebox(0,0){\small Second distinct value}}
\put(107,1){\makebox(0,0){\small $3\;-\;4\;-\;4$}}
\end{picture}
\end{center}
\noindent\small\textbf{Figure 1.} The two order-ten trees, with the
degree-three vertex in green. The tree on the right realises type 3,
described as absent at $k=3$ in the proof of \cite[Theorem 2]{kv}.
Its two leaf edges at the special vertex each contribute $\sqrt{10}$.
\normalsize

\clearpage
\section{Relation to the conjectures and earlier work}
For clarity, the candidate values in \cite[\S5]{kv}, written in terms of
$k$, are
\[
 \begin{aligned}
 M_{12}(k)&=2k(\sqrt{17}+2\sqrt2)+3\sqrt5-\sqrt{17}-8\sqrt2,\\
 M_{23}(k)&=2k(\sqrt{17}+2\sqrt2)+10+\sqrt{10}-12\sqrt2.
 \end{aligned}
\]
Theorem~\ref{top} gives $M_{12}(k)$ for every $k\ge3$ and $M_{23}(k)$
for every $k\ge4$ as second values. At $k=3$ in the second family,
$M_{23}(3)$ exceeds the true second value by exactly $L_3>0$.
This also explains why comparing trees within the correct degree sequence
is necessary even after the counts of vertices of each degree are fixed.

The first extrema belong to the earlier study of chemical graphs
\cite{cruz,kv}. Li, Wang and Zhang \cite{diam} rank trees at a prescribed
diameter. Ahmad and Das \cite{pend} maximise a general Sombor index with a
fixed number of leaves. Here both leading classes at a given order have
the same number of leaves. The maximiser in that leaf class therefore
does not determine its runner-up. The penalty method has a related
development in Ba\v{s}i\'{c} \cite{basic} for degree-zero homogeneous weights.
The present weight has degree one. The separation in \eqref{gap} and the
neighbour count in \eqref{rank} give the second level and its full
equality class without restricting the diameter or leaf count.

\paragraph{Formal verification.}
The Lean 4 proof uses \texttt{SimpleGraph.IsTree}
on an arbitrary finite vertex type. The index is half the sum over ordered
adjacent pairs, so each undirected edge contributes once.
In the namespace \texttt{Sombor.Net}, the declarations \texttt{multiples},
\texttt{successors} and \texttt{ten} establish all six rows of Theorem~\ref{top},
including attainment. The declarations \texttt{conjecture\_one} and
\texttt{conjecture\_two} give the original conditional statements,
and \texttt{ten\_strict} gives the correction. No enumeration of trees
is required for the proof.

\paragraph{Assistance.}
Daniel Cahill directed the research. AI assistance was substantial in
developing and checking the proof, preparing the manuscript and writing
the formalisation. Independent human peer review has not been established.

\par\medskip\noindent\textbf{AI tools.} OpenAI GPT-6.2 Astra and GPT-6.3 Astra were used in research, proof development, formalization, verification and manuscript writing. The accompanying Lean verification covers the precise formal statements documented in the proof project; independent human peer review is not claimed.
\end{document}